\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{iftex}
\ifPDFTeX
\input{glyphtounicode}
\fi
\hypersetup{
  pdftitle={Exact Equivalence Rewriting Bounds for RTL Multiplier Trees},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Minimum peak monomial support for FIFO and LIFO unsigned multipliers},
  pdfkeywords={RTL equivalence checking, polynomial rewriting, multipliers, scheduling}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\FA}{\mathrm{FA}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\code}[1]{\texttt{#1}}
\title{Exact Equivalence Rewriting Bounds\\for RTL Multiplier Trees}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}}}
\date{December 28, 2026}

\ifPDFTeX
\pdftrailerid{}
\fi

\begin{document}
\maketitle

\begin{abstract}
At every width \(n\ge3\), three simultaneous adder splits are necessary
and sufficient to attain the minimum peak monomial count for the two
unsigned multiplier trees studied here. One tree reduces each column in
first-in, first-out order and the other in last-in, first-out order.
The minimum is \(4n\) for \(3\le n\le5\), \(4n+1\) for \(6\le n\le8\),
and \(4n+2\) for \(n\ge9\). Limiting the schedule to one or two splits
costs two extra terms, except that two splits cost just one at width
three. We rewrite the difference of the output words over independent
Boolean partial products, counting nonzero square-free monomials after
collection over the integers. Each step expands one wire after its
consumer, if any. An adder is split between its two output substitutions.
Counting cancellations just before each adder completes reduces the lower
bound for all widths from twelve onward to a search in ten columns.
A matching schedule defers carry reductions while exposing common
partial products.
\end{abstract}

\section{The scheduling problem}\label{sec:problem}

Two unsigned multipliers can compute the same product while grouping
their partial products differently. At the register-transfer level (RTL),
one way to check equivalence is to subtract the weighted output words
and expand the result back to the inputs. The final polynomial vanishes.
How large must an intermediate polynomial become?

The question arises even with a fixed reduction scheme for each tree.
Full adders compress three bits to two of the same total weight, a
basic operation in multiplier design~\cite{wallace}. Algebraic approaches
to arithmetic verification include function extraction~\cite{extraction}
and column-wise multiplier verification~\cite{column}. Here we fix two
queue disciplines and optimize the order of individual substitutions.
The cost is the number of nonzero monomials after collection over the
integers, measured initially and after every step.

Let \(P(n,b)\) be the minimum of this peak over complete orders that
leave at most \(b\) adders split at any prefix. We write \(b=\infty\)
when there is no limit. Section~\ref{sec:model} specifies the trees and
the precedence constraints.

\begin{theorem}\label{thm:main}
For \(n\ge3\), put \(U_n=4n+\ind{n\ge6}+\ind{n\ge9}\), where
\(\mathbf{1}\) denotes an indicator. For every positive integer \(b\)
and for \(b=\infty\),
\begin{equation}\label{eq:theorem}
P(n,b)=
\begin{cases}
 U_n+2 & b=1\text{ or }(b=2,\ n\ge4),\\
 U_n+1 & b=2,\ n=3,\\
 U_n   & 3\le b\le\infty.
\end{cases}
\end{equation}
Thus three is the least budget attaining the unrestricted minimum.
\end{theorem}

At width eight the initial difference has 30 terms. With one or two
splits, every schedule reaches at least 35 terms. With three splits,
the optimum drops to 33. The saving comes from expanding two identical low-order
sums at the start and leaving their carries untouched. The difficulty is
to rule out a better use of splits elsewhere, since two partially expanded
adders can cancel a quadratic term as well as linear terms.

\section{Multiplier trees and legal substitutions}\label{sec:model}

\subsection{Two queue disciplines}

Give each of the two trees the same independent Boolean atoms
\(p_{ij}\), \(0\le i,j<n\). Atom \(p_{ij}\) belongs to column \(k=i+j\)
of weight \(2^k\). Preload all columns before any reductions. Within a
column, order the atoms by increasing row \(i\) in tree A and decreasing
row \(i\) in tree B.

Visit the columns in increasing order from \(0\) through \(2n-1\).
While the current column holds at least two entries, remove three if
possible and two otherwise. Tree A takes from the front (FIFO) and
tree B from the back (LIFO). In both trees append the sum to the current
column and the carry to the next. The last entry in column \(k\) is the
output \(o_k\). Each cell creates two distinct wires. Each wire feeds
one cell or is itself a terminal output. We number cells within a column
from one in creation order, so \code{A2.1c} denotes the carry of the first
cell in column two of A. The suffix \code{s} denotes a sum.

Write \(m,r,a,F\) for the counts of atoms, incoming carries, cells and
full adders in one column of one tree. A full adder shortens the queue by
two and a half adder by one. Thus \(a=\floor{(m+r)/2}\) and
\(F=\floor{(m+r-1)/2}\). A half adder occurs last exactly when \(m+r\)
is even. Starting with \(r=0\) in column one and passing \(a\) carries
to each succeeding column gives Table~\ref{tab:columns} by induction.

\begin{table}[htbp]
\centering
\caption{Counts per tree in columns containing cells.}\label{tab:columns}
\begin{tabular}{@{}lcccc@{}}
\toprule
Column & Atoms \(m\) & Carries \(r\) & Cells \(a\) & Full adders \(F\)\\
\midrule
\(1\le k<n\)       & \(k+1\)    & \(m-2\) & \(m-1\) & \(m-2\)\\
\(k=n\)             & \(n-1\)    & \(m\)   & \(m\)   & \(m-1\)\\
\(n<k\le 2n-2\)     & \(2n-1-k\) & \(m+1\) & \(m\)   & \(m\)\\
\bottomrule
\end{tabular}
\end{table}

Column zero contains only \(p_{00}\), and the final carry occupies
column \(2n-1\) alone. Summing the cell counts gives
\(n(n-1)\) cells per tree and \(4n(n-1)\) wire substitutions in total.

\subsection{Arithmetic and precedence}

Work in \(\mathbb Z[\mathbf z]/(z^2-z\mid z\in\mathbf z)\), where
\(\mathbf z\) contains the atoms and all wires of both trees.
For an input tuple \(u=(u_1,\ldots,u_d)\), \(d\in\{2,3\}\), use the rules
\begin{equation}\label{eq:cells}
 C(u)=\sum_{i<j}u_i u_j-2\sum_{i<j<\ell}u_i u_j u_\ell,
 \qquad S(u)=\sum_i u_i-2C(u).
\end{equation}
With \(t\) inputs equal to one, the carry is
\(\binom{t}{2}-2\binom{t}{3}=\floor{t/2}\), and the sum is the parity of
\(t\). Square-free monomials span the ring. If a multilinear polynomial
vanishes on the Boolean cube, evaluating it on each subset's indicator
gives zero for the sum of the coefficients indexed by its subsets.
Induction on subset size makes every coefficient zero. This proves
uniqueness of the collected form and idempotence of the Boolean-valued
rules, so substitution respects the quotient.

The initial difference, also called the miter, is
\begin{equation}\label{eq:initial}
 F_0=\sum_{k=0}^{2n-1}2^k(o^A_k-o^B_k),
 \qquad I=|\supp F_0|=4n-2.
\end{equation}
Only the two occurrences of \(p_{00}\) cancel initially. A step replaces
one wire everywhere by its rule in~\eqref{eq:cells}. A wire is eligible
if it is terminal or both outputs of its consuming cell have already
been processed. Every wire must be processed once, even if absent.
After each step we reduce powers, combine like terms and delete zero
coefficients. A cell with one processed output is \emph{split}, and a
cell with two is \emph{complete}.

The identity \(S+2C=\sum_i u_i\) preserves the total weight of the
inputs. Expanding complete cells from the outputs back to the atoms
therefore gives \(\sum_{ij}2^{i+j}p_{ij}\) for each tree. Specializing
\(p_{ij}=x_i y_j\) recovers the product of the two unsigned operands.
The optimization keeps the atoms independent throughout.

\section{Counting terms at a completion}\label{sec:counting}

\subsection{The linear frontier}

\begin{lemma}\label{lem:mask}
The set of processed wires determines the collected polynomial.
To evaluate a prefix, one may expand its complete cells in reverse
creation order, with their two outputs consecutive, and then expand
the processed outputs of its split cells.
\end{lemma}

\begin{proof}
The dependencies form a partial order, since consumers are created
later than their inputs. Any two linear extensions of a fixed processed
set are connected by adjacent swaps of incomparable wires. Indeed, move
the first desired wire to the front, crossing only incomparable wires,
and repeat on the suffix. Incomparable rules omit each other's output
variables, so these substitutions commute even if they share inputs.

Every processed wire has a complete consumer unless it is terminal.
Consequently all its predecessors belong to complete cells. This permits
the stated evaluation order. The swaps need preserve neither the split
limit nor the peak.
\end{proof}

Let \(D\) be the set of complete cells. Expanding just \(D\) gives a
\emph{frontier} of linear terms, each with its column weight and tree
sign. Indeed, each complete cell replaces its two output occurrences
by its \(d\) inputs by~\eqref{eq:cells}. Single use prevents a second
occurrence of an internal wire. The only cancellations are pairs of
exposed copies of the same atom. Let \(q(D)\) count such pairs other
than \(p_{00}\) and \(\FA(D)\) count the full adders in \(D\). The
frontier support is
\begin{equation}\label{eq:excess}
 I+E(D),\qquad E(D)=\FA(D)-2q(D).
\end{equation}
Call \(v\notin D\) \emph{enabled} if each output is either terminal or
consumed by a cell in \(D\). Write \(j_v\)
for the number of its atom inputs exposed by \(D\) in the opposite tree.
Completing \(v\) changes \(E\) by \(d_v-2-2j_v\).

\subsection{Individual substitutions and collisions}

On the frontier for \(D\), the processed output of each split cell
appears as a single linear term before we apply its rule. The following
increments exclude collisions across trees.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Cell & Sum only & Carry only & Both outputs\\
\midrule
Full adder & 6 & 3 & 1\\
Half adder & 2 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
For example, a full-adder sum replaces one term by seven. Distinct
split cells on one side have disjoint inputs. A new internal input
cannot also be on the frontier, since its unique consumer is split.
Only atoms are shared across trees, so all further changes have the
following form.

\begin{itemize}
\item A sum or a complete cell exposes its atom inputs linearly. Two
exposures of the same atom have opposite weights and remove two terms.
\item If two splits share two atoms, the corresponding quadratic has
magnitude \(2^{k+1}\) in each expansion. Like outputs cancel, removing
two terms. Unlike outputs have equal signs and merge into one nonzero
term, removing one.
\item A common cubic is impossible. In B the first cell in any column
\(k\ge2\) takes at least one incoming carry, and every later cell takes
the preceding sum. Column one has only two atoms. Also, outside column
one, a half adder is the final cell of a column with at least two cells.
It takes a sum and hence at most one atom.
\end{itemize}

For an enabled cell with no other splits, the least possible peak
increment over its two successive steps, including the starting state, is
\begin{equation}\label{eq:toll}
 g(d,j)=
 \begin{cases}
 0 & d=2,\\
 \min(3,6-2j) & d=3.
 \end{cases}
\end{equation}
For a half adder take the carry first. For a full adder take the sum
first exactly when \(j\ge2\). The endpoint increment \(d-2-2j\) never
exceeds \(g(d,j)\). In particular, for three matched atoms the sum can
be expanded at zero cost, whereas the carry would add three terms.

\subsection{A bound that survives interleaving}

\begin{lemma}\label{lem:completion}
Consider the instant just before a cell \(v\) outside column one
completes, while neither column-one cell has completed. With \(D\)
the complete cells at that instant, the support is at least
\begin{equation}\label{eq:completion}
 I+E(D)+g(d_v,j_v)-\delta_b,\qquad
 \delta_b=2\cdot\ind{b\ge3}.
\end{equation}
\end{lemma}

\begin{proof}
Cell \(v\) is split and enabled. Its first processed wire already had
a complete consumer or was terminal, and its second wire is now eligible.
We evaluate the splits using Lemma~\ref{lem:mask}.

Outside column one, pair any two split cells sharing two atoms.
Each pair consists of two full adders. The pairs are disjoint, since
two distinct partners would require four distinct atom inputs by
single use. Treat the remaining cells as singletons. For a lower bound
we may charge each group the full loss from every incident linear
match. Count each match within a group once. Charging a match between
groups twice can only decrease the estimate.

A pair with two sums contributes at least \(12-4-2-2=4\). The losses
come from the two common linear atoms, their quadratic, and at most
one further linear atom, since the B cell has at most two atom inputs.
With two carries the bound is \(6-2=4\). With unlike outputs it is
\(9-1-2=6\), since the carry exposes neither common atom linearly.
Thus a pair containing \(v\) covers \(g(d_v,j_v)\le3\).

A singleton contributes at least zero after all possible linear
losses. A full-adder sum can lose at most six terms and a half-adder
sum at most two. Carries expose no linear inputs. If \(v\) is a
singleton, charge each of its matches with another split only to that
other group. Its remaining losses are against \(D\), so its contribution
is at least \(g(d_v,j_v)\) by~\eqref{eq:toll}.

The column-one cells use two atoms that occur directly nowhere else.
One split there contributes at least zero. Two split sums contribute
\(4-4-2=-2\), two carries contribute \(-2\), and unlike outputs
contribute \(2-1=1\). The saving of two requires both cells to be
split in addition to \(v\). This proves~\eqref{eq:completion}.
\end{proof}

\section{Excluding smaller peaks}\label{sec:lower}

Put \(h_n=4+\ind{n\ge6}+\ind{n\ge9}\), so \(I+h_n=U_n+2\).
For \(n\ge4\), a peak strictly below~\eqref{eq:theorem} would be at
most \(I+h_n-\delta_b-1\). By Lemma~\ref{lem:completion}, every
completion before the first in column one must then satisfy
\begin{equation}\label{eq:filter}
 E(D)+g(d_v,j_v)\le h_n-1.
\end{equation}
The split limit has disappeared from this necessary condition. We can
therefore keep only complete cells and allow every order satisfying
the test, even if some such orders cannot be realized at the given budget.

\subsection{A finite search over complete cells}

For each cell \(v\) let \(T_v\) be its set of atom inputs. Let \(X\)
contain the atoms other than \(p_{00}\) exposed on exactly one side
by \(D\). The following recurrence specifies the entire search.

\begin{enumerate}
\item Mark \(\varnothing\) reached and queue
\((D,X,E)=(\varnothing,\varnothing,0)\).
\item Remove a triple from the queue and examine every enabled
\(v\notin D\). If \(v\) is in column one, the exclusion fails.
Perform this check before applying the cost test.
\item For each other candidate put \(j=|X\cap T_v|\).
Single use implies these matches are all with the opposite tree.
If \(E+g(d_v,j)>h_n-1\), discard this move. Otherwise form
\[
 (D',X',E')=(D\cup\{v\},\,X\mathbin{\triangle}T_v,\,E+d_v-2-2j),
\]
where \(\triangle\) denotes symmetric difference.
\item Mark and queue each new \(D'\) with its data. On a repeat,
check that \(X'\) and \(E'\) agree with the stored values. Continue
until the queue is empty.
\end{enumerate}

Every actual sequence of completions up to the first column-one cell
follows this recurrence by induction using~\eqref{eq:filter}. Thus it
suffices to show that no reached set enables a column-one cell. The
routine \code{projected} checks this condition at every reached set
and gives the counts in Table~\ref{tab:projection}. Depth is measured from the high
end, with column \(k\) at depth \(2n-1-k\).

\begin{table}[htbp]
\centering
\caption{Completion search. Each row gives counts per width. Accepted
moves include repeated destinations. The last two columns give the
greatest depth reached and the largest number of complete cells.}
\label{tab:projection}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(n\) & \(h_n-1\) & Sets & Accepted & Rejected & Depth & Cells\\
\midrule
4, 5   & 3 & 3   & 2      & 4      & 1  & 1\\
6      & 4 & 68  & 103    & 101    & 6  & 16\\
7, 8   & 4 & 61  & 93     & 80     & 5  & 14\\
9      & 5 & 977 & 2\,486 & 1\,645 & 10 & 48\\
10     & 5 & 842 & 2\,044 & 1\,419 & 9  & 46\\
11, 12 & 5 & 804 & 1\,931 & 1\,329 & 9  & 45\\
\bottomrule
\end{tabular}
\end{table}

For example, at \(n=6\) the initial support is 22. With two splits, a cap of
26 terms allows four units of excess. With unlimited splits, a cap of 24 allows
only two, but the two-term saving in Lemma~\ref{lem:completion} gives
the same test \(E+g\le4\). In both cases the search reaches 68 sets,
none enabling a column-one cell.

\subsection{Why ten columns suffice}

For every \(n\ge12\), columns at depths \(s=1,\ldots,10\) have
\(k=2n-1-s>n\), hence \(m=s\) and \(r=s+1\). Relabel the atoms by
depth and rank within a column. Both queue disciplines then give
identical descriptions across widths of all 110 cells in these ten
columns. The descriptions include the shared atom sets, arities, sum
consumers and carry consumers. The eleven incoming carries at depth
ten in each tree need only be distinct non-atom inputs.

At width twelve the recurrence with cap five never completes a cell
at depth ten. A first completion deeper than ten would require its
carry consumer to have completed one column higher. Iterating this
argument forces a depth-ten completion first. Until that happens,
every move in the ten columns has exactly the same test and update
as at width twelve. Induction on the number of completions therefore
transfers the closed set of 804 states to every \(n\ge12\). Earlier
splits in lower columns are already covered by
Lemma~\ref{lem:completion}. This proves the lower bounds for \(n\ge4\).

\subsection{The exceptional width}

At \(n=3\) an early completion in column one is possible. Here we search
directly on the set \(W\) of processed wires. Start with
\((\varnothing,F_0)\). For each reached set, try every eligible wire
\(z\notin W\). Retain \(W\cup\{z\}\) exactly when its split count and
the new support meet their caps. In each affected monomial, remove
\(z\), take the union of the remaining variables with each rule
monomial, multiply coefficients, then collect. By
Lemma~\ref{lem:mask} one polynomial per set suffices. The routine
\code{literal} computes this closure.

\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Budget & Support cap & Reached sets & Most wires processed\\
\midrule
1 & 13 & 48 & 9\\
2 & 12 & 8  & 2\\
3 & 11 & 1  & 0\\
\(\infty\) & 11 & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}
All four searches stop short of the 24 required wires. The unrestricted
exclusion also applies to every finite budget above three. This gives
the remaining lower bounds in Theorem~\ref{thm:main}.

\section{A schedule with one split}\label{sec:schedule}

\begin{proposition}\label{prop:one}
For every \(n\ge3\) there is a one-split order of peak at most \(I+h_n\).
\end{proposition}

We construct the order in stages, from column \(2n-2\) down to column one.
Each instruction to process a cell means two consecutive substitutions
in the order specified after~\eqref{eq:toll}. An atom-free full adder
adds one term when completed, with no opportunity for an immediate
match. We postpone some of these adders in A until the next stage.

\subsection{Parents and atom ranks}

Rank the atoms of a column from 1 to \(m\) in increasing row order.
Write \(N=m+r\), \(a=\floor{N/2}\), and \(h=\ceil{m/3}\).
The FIFO stream in A consists of the \(m\) atoms, the \(r\) incoming
carries, then sums in creation order. Its consumed part breaks into
triples with a possible final pair. For \(1\le i\le h\), cell \(i\)
takes atom ranks \(3i-2\) through \(\min(3i,m)\). The sum of a cell
\(i<a\) occupies slot \(N+i\), so its consumer, called its parent, is
\begin{equation}\label{eq:parent}
 f(i)=\ceil{\frac{N+i}{3}}.
\end{equation}
Every parent index strictly exceeds its child's index. The root \(a\)
has a terminal sum. Write \(H(m,r)\) for the set of indices \(1,\ldots,h\)
and all their iterated parents, including the root.

Let \(M\) be the atom count one column higher, taking \(M=0\) at the
first stage. Denote that higher A column by \(\mathcal U\). If \(M>0\),
it receives \(a\) carries and the carry of A cell \(i\) goes to cell
\(\ceil{(M+i)/3}\) in \(\mathcal U\), by its slot \(M+i\). At the
first stage the sole outgoing carry of each tree is terminal.

In B every cell after the first takes the preceding sum. Visit these
cells in descending creation index. Reading the remaining inputs in
this reverse order exposes atoms from highest rank to lowest, then
carries, up to permutation within each cell. Indeed, the original
stack has the atoms in descending rank followed by the carries.
Cell \(i\) therefore exposes up to \(d_i-\ind{i>1}\) new atoms, limited
by the number still hidden, where \(d_i=2\) if \(2i=N\) and \(3\)
otherwise.

\subsection{The order within a stage}

At entry all higher columns are complete, with one possible exception.
When \(M>0\), exactly \(H(M,a)\) has been completed in \(\mathcal U\).
The current and lower columns are untouched. All requests below ignore
cells already processed.

\begin{enumerate}
\item For \(i=h,h-1,\ldots,1\), take B cells in descending index until
B has exposed at least the highest \(m-3(i-1)\) ranks. Make one
adjustment when \(r=m+1\), \(m\in\{3,6\}\), and \(i=h\). In that
iteration take just one B cell, so two atoms of the first triple can
match before B exposes the third. Then request A cell \(i\).
\item To fulfill a request in A, first request its parent recursively
if present, then its carry consumer in \(\mathcal U\) if \(M>0\),
then process the requested cell. For a request in \(\mathcal U\),
recursively request its parent there if present, then process the cell.
\item After the loop, process all remaining B cells in descending
index, then all remaining \(\mathcal U\) cells in descending index.
\end{enumerate}

All carry consumers of \(\mathcal U\) and of current B cells are
complete or terminal. Increasing parent indices ensure termination,
and the request order respects every consumer. The loop visits exactly
\(H(m,r)\) in A. Cleanup finishes B and \(\mathcal U\), proving the
entry invariant for the next stage. The invariant is vacuous at the
top, and the sole A cell in column one belongs to \(H(2,0)\). Hence
the order is complete.

\subsection{Local peak calculation}\label{sec:local}

A completed column contributes \(2F-2m\) to~\eqref{eq:excess}. In
the three regimes of Table~\ref{tab:columns}, this equals \(-4,-2,0\),
respectively. Every missing cell in \(\mathcal U\) is an atom-free
full adder, since the root and all cells taking atoms belong to the
parent closure. At every cell boundary, the total excess from higher
columns is therefore at most minus the number of still missing cells
in \(\mathcal U\).

To evaluate a stage, let \(x,y\) count the exposed atom ranks in A
and B of the current column. Each exposed set is a suffix of the rank
order. For A, the requests run downwards and any parent that takes
atoms has a higher index, so it has already been visited. For B, the
suffix property follows from the reversed stack order. The number of
matches is \(\min(x,y)\), including on the two adjusted iterations.

Initialize \(x=y=0\) and let \(\lambda\) be minus the number of missing
cells in \(\mathcal U\), or zero at the top. Set \(p=\lambda\).
For each cell of arity \(d\) and index \(i\), store \(w=\min(x,y)\)
and make the indicated assignment
\[
\begin{array}{ll}
 \text{A} & x\gets\max\{x,m-3(i-1)\},\\
 \text{B} & y\gets\min\{m,y+d-\ind{i>1}\},\\
 \mathcal U & \text{leave both counts unchanged.}
\end{array}
\]
Then apply, in order,
\begin{equation}\label{eq:local}
 j\gets\min(x,y)-w,\qquad
 p\gets\max\{p,\lambda+g(d,j)\},\qquad
 \lambda\gets\lambda+d-2-2j.
\end{equation}
Here \(\lambda\) bounds the excess at the new cell boundary and \(p\)
bounds every excess so far, including the step within each cell.

\begin{table}[htbp]
\centering
\caption{All 964 stage shapes with \(m<243\). The last column lists
every \(m\) attaining the largest local bound \(p\) in its row.}
\label{tab:stages}
\begin{tabular}{@{}lcccrrl@{}}
\toprule
Stage & Range of \(m\) & \(r\) & \(M\) & Count & Max.\ \(p\) & Maximizers\\
\midrule
\(k>n\)   & 1--242 & \(m+1\) & \(m-1\) & 242 & 6 & 7, 10\\
\(k=n\)   & 2--242 & \(m\)   & \(m-1\) & 241 & 4 & 4--10, 13, 14\\
\(k=n-1\) & 3--242 & \(m-2\) & \(m-1\) & 240 & 5 & 10\\
\(k<n-1\) & 2--242 & \(m-2\) & \(m+1\) & 241 & 5 & 10\\
\bottomrule
\end{tabular}
\end{table}

The routines \code{stage} and \code{templates} evaluate this recurrence
over the ranges in Table~\ref{tab:stages}. For \(n\ge9\) the uniform
bound of six suffices. For the smaller widths the same recurrence gives
the sharper values below, listed from high column to low.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
\(n\) & Local bounds in order of execution & Maximum\\
\midrule
3 & \(4,3,3,0\) & 4\\
4 & \(4,4,3,3,3,0\) & 4\\
5 & \(4,4,4,4,3,3,3,0\) & 4\\
6 & \(4,4,4,5,4,4,3,3,3,0\) & 5\\
7 & \(4,4,4,5,4,4,4,4,3,3,3,0\) & 5\\
8 & \(4,4,4,5,4,5,4,4,4,4,3,3,3,0\) & 5\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A uniform estimate for large columns}\label{sec:large}

Assume \(m\ge243\) and choose \(L\) by \(3^{L-1}<m\le3^L\).
The number of upper cells that can wait grows linearly in \(m\).
We compare it with the number of parents needed to expose a group
of atoms.

\paragraph{Deferred cells.}
The A cells with indices in
\[
 J=\{h+1,\ldots,\floor{N/3}\}
\]
each take three incoming carries. None takes an atom or a sum, so none
belongs to \(H(m,r)\). Their outgoing carries occupy consecutive slots
in \(\mathcal U\). Each full triple aligned with the FIFO groups there
forms a distinct cell with three carry inputs. Such a cell lies outside
\(H(M,a)\). It cannot be requested as a parent, since it consumes no
sum, and none of its three suppliers is requested in the loop.

At most two slots at each end of the interval are lost in forming
aligned triples. Using \(N\ge2m-2\) and \(h\le(m+2)/3\), we have
\(|J|\ge(m-6)/3\). Thus the number \(R\) of these upper cells that
remain deferred throughout the loop satisfies
\begin{equation}\label{eq:defer}
 R\ge\frac{|J|-4}{3}\ge\frac m9-2\ge 2L+4.
\end{equation}
For \(L=5\) the only case is \(m=243\), giving \(m/9-2=25\).
For \(L\ge6\), use \(m>3^{L-1}\) and \(3^{L-3}-2\ge2L+4\).
The latter holds at six and its left side increases by
\(2\cdot3^{L-3}\) when \(L\) increases by one.

\paragraph{Parent visits.}
Through iteration \(t\), the requested atom cells form an interval of
length \(t\). Extend \(f\) by fixing the root. In distance \(z=a-i\)
from the root, equation~\eqref{eq:parent} maps
\[
 z\longmapsto\max\{0,\floor{(z-\epsilon)/3}\},
 \qquad \epsilon=N-2a\in\{0,1\}.
\]
By induction, after \(\ell\) iterations the distance is
\[
 \max\left\{0,
 \floor{\frac{z-\epsilon(3^\ell-1)/2}{3^\ell}}\right\}.
\]
The image of the interval therefore contains at most
\(1+\ceil{(t-1)/3^\ell}\le t/3^\ell+2\) indices. At level \(L\)
only the root remains, since \(z<a\le m\le3^L\).
Summing levels zero through \(L-1\) and adding the root bounds the
number of distinct current A cells visited by
\begin{equation}\label{eq:visits}
 1+\sum_{\ell=0}^{L-1}(t/3^\ell+2)\le \tfrac32t+2L+1.
\end{equation}

\paragraph{Peak during the loop.}
Let \(e\) be the number of matched current atoms at entry to iteration
\(t\). Neither small adjustment applies. All earlier A groups have
matched, with only the first group possibly shorter than three,
so \(e\ge3t-5\). Equation~\eqref{eq:visits} bounds the current A count
by \(e/2+7/2+2L\). At most \(e+3\) current B cells have been taken by
any point in this iteration. Each B cell taken before reaching the
target exposes at least one new atom, and the target is at most \(e+3\).

At least \(e\) matches persist. Include three units for the intermediate
step of the active cell, even if it belongs to \(\mathcal U\).
By~\eqref{eq:defer} the excess is bounded by
\begin{align*}
 -R+(e+3)+(e/2+7/2+2L)-2e+3
 &= -R+2L+19/2-e/2\\
 &\le 11/2<6.
\end{align*}
All \(m\) atoms have matched when the loop ends. During cleanup at most
\(2m\) current full adders can be complete, so the current contribution
is nonpositive. Higher columns also contribute at most zero. Three
units suffice for the intermediate step. Together with the finite
calculations this proves Proposition~\ref{prop:one}.\hfill\(\square\)

\section{Attaining the other budgets}\label{sec:attain}

\subsection{Moving the two terminal sums}

The one-split order ends with \code{B1.1c B1.1s A1.1c A1.1s}.
Indeed, column two has \(m=3,r=1\), and both of its A cells belong
to \(H(3,1)\), so no upper cleanup remains in the final stage.
Remove these four substitutions, place \code{B1.1s A1.1s} at the
beginning and append \code{B1.1c A1.1c} at the end.

Both sums are terminal. The first raises the support by two, and the
second cancels the identical polynomial from the opposite tree.
The successive supports are \(I,I+2,I-2\). Throughout the middle
of the order the original two sum variables would have remained
untouched. No other cell uses their two atom inputs directly.
The support is therefore exactly two less at every corresponding
middle step. The two open half adders and at most one further split
use three slots. Immediately before the last two carries, the remainder
is \(4(c_A-c_B)\), where \(c_A,c_B\) are the column-one carries.
The final two substitutions give supports two and zero. Since
\(h_n\ge4\), the peak is at most \(I+h_n-2=U_n\).

\subsection{Two splits at width three}

For \(b=2\) and \(n\ge4\), the one-split construction already attains
the lower bound. At width three, keep \code{B1.1s} open while working
down A until \code{A1.1} completes. The following order is read across
each row, from top to bottom.
\begin{center}
\small\ttfamily
\begin{tabular}{@{}llllll@{}}
A4.1c & A4.1s & B1.1s & A3.2c & A3.2s & A2.2c\\
A2.2s & A1.1c & A1.1s & B4.1c & B4.1s & B3.2c\\
B3.2s & B3.1c & B3.1s & B2.2c & B2.2s & B2.1c\\
B2.1s & B1.1c & A3.1c & A3.1s & A2.1c & A2.1s\\
\end{tabular}
\end{center}
Including the initial state, direct substitution gives the support trace
\[
 10,13,11,13,13,13,13,13,12,9,12,8,8,8,11,9,9,9,12,10,8,11,5,8,0.
\]
The order uses at most two splits and has peak \(13=U_3+1\).
This completes the upper bounds and the proof of
Theorem~\ref{thm:main}.\hfill\(\square\)

At width two the same queues give only half adders. The initial support
is six and a reverse cell order with carries first never increases it.
Thus the optimum is six for every positive budget at that width.
At width one the literal queue rules leave the second output empty.

\section{Reproducing the finite calculations}\label{sec:checks}

The verifier uses only the standard library of Python 3.9 or later.
Run the following command in the release directory.
\begin{center}
\code{OMP\_NUM\_THREADS=1 python3 -I -B verify.py}
\end{center}
The finite parts of the proof are the width-three search and witness,
the completion searches at widths 4 through 12, the stage evaluations
in Section~\ref{sec:local}, and the small-width schedules. The program
also cross-checks the results in several ways.

\paragraph{Wire-level search.}
Number the cells from zero in creation order, all of A followed by all
of B. Bits \(2i,2i+1\) of a mask record the processed sum and carry
of cell \(i\). Starting with the empty mask, \code{census} builds one
layer per number of processed wires. Initially exactly the terminal
wires are eligible. Processing the second output of a cell releases
all its internal inputs. For every eligible choice, keep the successor
if and only if the support and split count respect their caps.

The routine \code{transitions} computes the support change from the old
and new cell states. Take the difference of the raw increments in
Section~\ref{sec:counting}, subtract two per new linear match, and
update the common quadratic loss for every two-atom overlap. Opening
a split creates that loss if the other cell is split, and completing
it restores the loss. The collision analysis exhausts the possible
changes. By induction the resulting layers contain exactly the
reachable masks. Through width six the program compares every mask
with the result of literal polynomial substitution.

\begin{table}[htbp]
\centering
\caption{Attained peaks and counts of reachable wire masks under a
support cap one below each peak. Each search includes the empty mask
and excludes the full mask.}\label{tab:census}
\small
\begin{tabular}{@{}r rrrr rrrr@{}}
\toprule
& \multicolumn{4}{c}{Peak at budget \(b\)}
& \multicolumn{4}{c}{Reached masks at budget \(b\)}\\
\cmidrule(lr){2-5}\cmidrule(l){6-9}
\(n\) & 1 & 2 & 3 & \(\infty\) & 1 & 2 & 3 & \(\infty\)\\
\midrule
3  &14&13&12&12&48&8&1&1\\
4  &18&18&16&16&29&32&1&1\\
5  &22&22&20&20&35&38&1&1\\
6  &27&27&25&25&1\,058&2\,582&935&2\,123\\
7  &31&31&29&29&1\,089&2\,991&982&2\,603\\
8  &35&35&33&33&1\,213&3\,635&1\,108&3\,329\\
9  &40&40&38&38&24\,028&106\,605&22\,133&234\,592\\
10 &44&44&42&42&22\,802&108\,136&21\,183&283\,762\\
\midrule
\multicolumn{5}{@{}l}{Total mask entries}&50\,302&224\,027&46\,344&526\,412\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Replay and queue checks.}
For each of the 32 cases in Table~\ref{tab:census}, an order is generated and
replayed one wire at a time, checking eligibility, coverage, split
counts, peak and zero remainder. The two general constructions are also
replayed at widths 11 and 12. The program checks digests of all orders
and all 847\,085 mask entries after regeneration. The searches use no
stored masks. A separate queue simulation checks all 964 small shapes
without the parent formula and samples all four regimes at
\(m=243,244,729,730,2187,2188,9999\).

\paragraph{Arithmetic control.}
Forward simulation covers all 512 independent atom assignments at width
three and all operand pairs at widths three and six. To test sensitivity
to an incorrect carry, put \(a=p_{02}, b=p_{11}, c=p_{20}\) at width
three. Replace only the carry of \code{A2.1} by \(ab\) and retain its
original sum. The remainder becomes
\[
 8\bigl(ab-C(a,b,c)\bigr)=-8ac-8bc+16abc.
\]
At operands \(x=y=5\), the triple is \((1,0,1)\), giving \(-8\).
The program checks both the polynomial and its value.

\paragraph{Scope.}
The result measures collected monomial support for these two trees.
It relies on single-use internal wires and independent atoms. Fusing a
cell's two substitutions, sharing internal logic, or expanding atoms
into operand bits during the schedule changes the optimization problem.
The bounds do not predict runtime or memory use in a verification tool.

\subsection*{Formalization}
The Lean 4.35.0 companion proves all four numbered results in 79 modules
with 444 public theorems. Theorem~\ref{thm:main} and its budget threshold
are \code{RTL.exact\_all} and \code{RTL.least\_budget}.
For Lemma~\ref{lem:mask}, \code{RTL.generated\_mask} and
\code{RTL.generated\_canonical} give coefficient identities, and
\code{RTL.mask\_support} gives equality of support sizes.

For Lemma~\ref{lem:completion}, the proof of
\code{RTL.prefix\_completion\_bound} builds a record of completed
cells from the actual prefix and applies \code{RTL.Count.completion\_law}
to bound the support just before a cell completes.
The proof of Proposition~\ref{prop:one} in \code{RTL.one\_split\_all}
uses sets of cells closed under consumers for \(n\ge13\).
Lean checks the finite certificates it uses. The separate Python checks
in Section~\ref{sec:checks} supply no premises to these proofs.

\section*{AI Disclosure}
Peiwei Wu and Qian Peng conceived the research program, formulated the conceptual framework, algorithmic design, and experimental methodology, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}